\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb}
\usepackage[a4paper,textwidth=152mm,hcentering,top=26mm,bottom=28mm,headsep=6mm]{geometry}
\usepackage{microtype}
\AtBeginDocument{\begingroup\footnotesize\fontencoding{OT1}\selectfont\endgroup}
\usepackage[hidelinks]{hyperref}
\hypersetup{
  pdftitle={A nonreflexive Grothendieck space with Grothendieck dual},
  pdfauthor={Samir Hamad},
  pdfsubject={The Grothendieck property of a Banach space and its dual}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\numberwithin{equation}{section}

\newcommand{\N}{\mathbb N}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\cfr}{\mathfrak c}
\newcommand{\eps}{\varepsilon}
\newcommand{\U}{\mathcal U}
\newcommand{\Ns}{\N^*}
\newcommand{\wstar}{\mathrm{w}^*}
\newcommand{\one}{\mathbf{1}}
\DeclareMathOperator{\ba}{ba}
\DeclareMathOperator{\conv}{conv}
\DeclareMathOperator{\dist}{dist}

\title[Grothendieck spaces with Grothendieck dual]
{A nonreflexive Grothendieck space\\with Grothendieck dual}

\author{Samir Hamad}
\email{hamad@math.uni-kiel.de}
\date{12 December 2026}


\begin{document}

\begin{abstract}
We construct a Banach space $X$ containing an isometric copy of
$\ell_1(\cfr)$, where $\cfr=2^{\aleph_0}$, such that both $X$ and $X^*$ have the Grothendieck
property. This gives a negative answer to a question of Diestel.
We also show that whenever a subspace $Z$ of $\ell_1(\Gamma)$ is
isomorphic to $\ell_1(S)$ for some set $S$, the dual of
$\ell_1(\Gamma)/Z$ has the Grothendieck property.
\end{abstract}
\maketitle

\section{Introduction}

A Banach space $X$ is said to have the \emph{Grothendieck property}
if every weak$^*$ convergent sequence in $X^*$ converges weakly.
In 1973 Diestel \cite[Problem~6]{diestel} asked whether a Banach
space $X$ must be reflexive whenever both $X$ and $X^*$ have the
Grothendieck property. See also Gonz\'alez and Kania
\cite[Problem~6]{gk}. We give a negative answer.

\begin{theorem}\label{thm:main}
There is a Banach space $X$ of density $\cfr=2^{\aleph_0}$ containing
$\ell_1(\cfr)$ isometrically such that both $X$ and $X^*$ have the
Grothendieck property.
\end{theorem}

The space $X$ is isomorphic to a quotient of $\ell_1(\cfr)$ by a
copy of $\ell_1(\cfr)$. To show that $X$ is Grothendieck we use
the particular embedding of this copy. For the dual we have the
following general result.

\begin{theorem}\label{thm:dual}
Let $S$ and $\Gamma$ be sets and let
$D\colon\ell_1(S)\longrightarrow\ell_1(\Gamma)$ be an isomorphic
embedding. Then $\ker D^*$ has the Grothendieck property. Equivalently,
the space
\[
             \big(\ell_1(\Gamma)/D\ell_1(S)\big)^*
\]
has the Grothendieck property.
\end{theorem}

We point out a consequence of Theorem~\ref{thm:main} concerning
Problems~3, 4 and 5 in \cite{gk}. Recall that a Banach space $E$
has Pe{\l}czy\'nski's property $(V)$ if, for every Banach space $F$,
each operator $T\colon E\to F$ which is not weakly compact restricts
to an isomorphism on some copy of $c_0$.

\begin{corollary}\label{cor:V}
There is a nonreflexive dual Banach space with the Grothendieck
property which contains no copy of $c_0$ and hence fails property~$(V)$.
\end{corollary}

\begin{proof}
Let $X$ be as in Theorem~\ref{thm:main}. Since $X$ is Grothendieck,
$X^*$ is weakly sequentially complete. Indeed, every weakly Cauchy
sequence in $X^*$ has a weak$^*$ limit and hence converges weakly.
Thus $X^*$ contains no copy of $c_0$. Applying the same argument to
$X^*$ shows that $X^{**}$, and hence $X$, is weakly sequentially
complete as well. Since $X^*$ is nonreflexive, its identity operator
is not weakly compact.
\end{proof}

We denote the closed unit ball of a Banach space $E$ by $B_E$ and
identify $E$ with its canonical image in $E^{**}$. We first work over
the reals. In Section~\ref{sec:construction} we construct the quotient
and show that it has the Grothendieck property.
Section~\ref{sec:selection} contains two selection lemmas for finitely
additive measures. We use them in Section~\ref{sec:dual} to prove
Theorem~\ref{thm:dual}. Section~\ref{sec:conclusion} completes the proof of
Theorem~\ref{thm:main} and treats the complex case.

\section{A Grothendieck quotient of \texorpdfstring{$\ell_1(\cfr)$}{ell-1(c)}}\label{sec:construction}

In order to show that a Banach space is Grothendieck it suffices to
obtain a uniform bound strictly smaller than one in the following
estimate.

\begin{lemma}\label{lem:gap}
Let $E$ be a Banach space. Suppose that there is $0\leq\theta<1$ such
that for every weak$^*$ null sequence $(x_n^*)$ in $B_{E^*}$ we have
\begin{equation}\label{eq:gap}
 \sup_{x^{**}\in B_{E^{**}}}\limsup_n |x^{**}(x_n^*)|\leq\theta.
\end{equation}
Then $E$ is Grothendieck.
\end{lemma}

\begin{proof}
Suppose otherwise. Passing to a subsequence and changing signs if
necessary, we can find a weak$^*$ null sequence $(y_n^*)$ in $B_{E^*}$
and $y^{**}\in B_{E^{**}}$ such that $\inf_n y^{**}(y_n^*)>0$. Put
\[
 d_m=\dist\bigl(0,\conv\{y_n^*:n\geq m\}\bigr),\qquad
 d=\lim_m d_m.
\]
Then $0<d\leq1$. Choose $0<r<d<t$ with $r/t>\theta$, and take $m$
such that $d_m>r$. By separation there exists $x^{**}\in B_{E^{**}}$
with $x^{**}(y_n^*)\geq r$ for every $n\geq m$. Since $d_j<t$ for
every $j$, we may choose successive convex blocks $u_k^*$ of
$(y_n^*)_{n\geq m}$ with $\|u_k^*\|<t$. The sequence $(u_k^*/t)$
is weak$^*$ null and $x^{**}(u_k^*/t)\geq r/t$, contrary to
\eqref{eq:gap}.
\end{proof}

Put $G=\ell_\infty$, $W=\ell_1(B_G)$ and let $Q\colon W\to G$
be given by $Qe_w=w$ for $w\in B_G$. Fix a linear isometry
$J\colon\ell_1\to G$. For example, take as the coordinates of $Jh$
all sums $\sum_{j=1}^m s_jh_j$, where $m\in\N$ and $s_j\in\{-1,1\}$.
On $\ell_1\oplus W$ consider the norm
\begin{equation}\label{eq:F}
 \|(h,b)\|_F=2\|Jh+Qb\|_\infty+\tfrac18\|b\|_1 .
\end{equation}
We denote the resulting space by $F$ and put $u_j=(e_j,0)$.
Since $\|h\|_1\leq\|Jh+Qb\|_\infty+\|b\|_1$, we have
\[
 \tfrac1{16}(\|h\|_1+\|b\|_1)
 \leq\|(h,b)\|_F\leq\tfrac{17}8(\|h\|_1+\|b\|_1).
\]
Also, $\|\sum_j h_ju_j\|_F=2\|h\|_1$.

\begin{lemma}\label{lem:block}
Let $(p_n)$ be a weak$^*$ null sequence in $B_{F^*}$ and suppose
that $a_n=\lim_j p_n(u_j)$ exists for every $n$. Then
$\limsup_n |a_n|\leq1/8$.
\end{lemma}

\begin{proof}
By \eqref{eq:F} and the Hahn--Banach theorem, applied to the embedding
$(h,b)\mapsto(Jh+Qb,b)$ into $G\oplus W$ with norm
$2\|g\|_\infty+\|b\|_1/8$, we may write
\[
 p_n(h,b)=g_n^*(Jh+Qb)+b_n^*(b),\qquad
 \|g_n^*\|\leq2,\quad \|b_n^*\|\leq1/8 .
\]
For each $w\in B_G$ we have
$g_n^*(w)+b_n^*(e_w)=p_n(0,e_w)\to0$. Consequently,
\begin{equation}\label{eq:bendova}
 \sup_{\Phi\in B_{G^{**}}}\limsup_n|\Phi(g_n^*)|
 \leq\sup_{w\in B_G}\limsup_n|g_n^*(w)|\leq\tfrac18 .
\end{equation}
Indeed, the first inequality follows from Bendov\'a's quantitative
Grothendieck theorem \cite[Theorem~1.1]{bendova} applied to
$g_1^*,-g_1^*,g_2^*,-g_2^*,\ldots$. For a bounded scalar sequence
$(t_n)$ the infimum of the diameters of the tails of
$t_1,-t_1,t_2,-t_2,\ldots$ equals $2\limsup_n|t_n|$.

Let $\Phi$ be a weak$^*$ cluster point of $(Je_j)$ in $B_{G^{**}}$.
As $g_n^*(Je_j)=p_n(u_j)$, we get $\Phi(g_n^*)=a_n$ for every $n$.
The assertion follows from \eqref{eq:bendova}.
\end{proof}

Let $I$ be a set of cardinality $\cfr$ and put
\[
 L=\ell_1(I)\oplus_1\Big(\bigoplus_{i\in I}F_i\Big)_1 ,
\]
where $F_i$ is a copy of $F$. We write $u_{i,j}$ for the copy of
$u_j$ in $F_i$. Every element of $L$ has countable
support. Since $|B_G|=\cfr$ and $\cfr^{\aleph_0}=\cfr$, we may
enumerate all sequences in $B_L$ as $(x_{i,j})_{j\geq1}$, $i\in I$. Define
\begin{equation}\label{eq:relations}
 D_0\colon\ell_1(I\times\N)\to L,\qquad
 D_0e_{i,j}=u_{i,j}-x_{i,j}.
\end{equation}
Notice that $L$ has already been fixed when the sequences are
enumerated. In particular, $x_{i,j}$ may have a nonzero component
in $F_i$.

\begin{proposition}\label{prop:quotient}
The operator $D_0$ is an isomorphic embedding. The space
\[
                   X=L/D_0\ell_1(I\times\N)
\]
is Grothendieck and contains $\ell_1(I)$ isometrically.
\end{proposition}

\begin{proof}
Let $\pi\colon L\to X$ be the quotient map. For $h\in\ell_1(I\times\N)$
and $y$ in the first summand of $L$, we have
\[
 \|y-D_0h\|\geq
 \Big\|y-\sum_{i,j}h_{i,j}u_{i,j}\Big\|
       -\Big\|\sum_{i,j}h_{i,j}x_{i,j}\Big\|
 \geq\|y\|_1+2\|h\|_1-\|h\|_1.
\]
This proves both that $D_0$ is bounded below and that $\pi$ is an
isometry on $\ell_1(I)$.

Let $(x_n^*)$ be a weak$^*$ null sequence in $B_{X^*}$ and fix
$x^{**}\in B_{X^{**}}$. By Goldstine's theorem and the norm density
of $\pi(B_L)$ in $B_X$, for each $j$ there exists $v_j\in B_L$ with
\[
 |x_n^*(\pi v_j)-x^{**}(x_n^*)|<1/j\qquad(1\leq n\leq j).
\]
Choose $i\in I$ such that $v_j=x_{i,j}$ for all $j$. The restrictions
$p_n=(x_n^*\circ\pi)|_{F_i}$ form a weak$^*$ null sequence in
$B_{F_i^*}$. By \eqref{eq:relations}, for each $n$,
\[
 p_n(u_{i,j})=x_n^*(\pi x_{i,j})\longrightarrow x^{**}(x_n^*)
       \qquad(j\to\infty).
\]
Lemma~\ref{lem:block} gives $\limsup_n|x^{**}(x_n^*)|\leq1/8$.
Now apply Lemma~\ref{lem:gap}.
\end{proof}

\section{Two selection lemmas}\label{sec:selection}

For a set $T$ we identify $\ell_\infty(T)^*$ with the space $\ba(T)$
of bounded finitely additive measures on the power set of $T$.
We write $\mu(f)$ for the integral of $f$ with respect to $\mu$
and $|\mu|$ for the variation of $\mu$.

Let $\Ns=\beta\N\setminus\N$ be the space of free ultrafilters on
$\N$. For $M\subseteq\N$ set $M^*=\{\U\in\Ns:M\in\U\}$. These sets
form a clopen base for $\Ns$, and $M^*\subseteq P^*$ if and only if
$M\setminus P$ is finite. Passing to a subsequence indexed by an
infinite set $M$ amounts to restricting the corresponding ultrafilter
limits to $M^*$. We will use the increasing enumeration of $M$ to
identify $M^*$ with $\Ns$.

\begin{lemma}\label{lem:constant}
Let $(g_j)$ be a sequence of bounded lower semicontinuous real
functions on $\Ns$. There is an infinite set $M\subseteq\N$ such that
each $g_j$ is constant on $M^*$.
\end{lemma}

\begin{proof}
Given an infinite set $P\subseteq\N$ and $\eps>0$, there is an
infinite $B\subseteq P$ such that
\[
  \sup_{P^*}g_j-\eps<g_j(\U)\leq\sup_{P^*}g_j
           \qquad(\U\in B^*).
\]
Indeed, the strict inequality holds on a nonempty relatively open
subset of $P^*$. Apply this observation successively to all pairs
$(g_j,1/k)$, $j,k\in\N$, obtaining a decreasing sequence $(M_n)$
of infinite subsets of $\N$. Choose $m_n\in M_n$ with $m_n<m_{n+1}$.
For $M=\{m_n:n\in\N\}$ we have $M^*\subseteq M_n^*$ for every $n$.
Thus the oscillation of each $g_j$ on $M^*$ is zero.
\end{proof}

We will use the following observation. If $\U\mapsto h_{\U}$ is a
bounded weak$^*$ continuous map from $\Ns$ into $\ba(T)$, we may
assume, after passing to an infinite subset of $\N$, that
$\U\mapsto |h_{\U}|$ is weak$^*$ continuous. In fact, by
Lemma~\ref{lem:constant} we can make $\|h_{\U}\|$ constant.
For $0\leq b\leq1$ in $\ell_\infty(T)$ the function
\[
 \U\longmapsto |h_{\U}|(b)
       =\sup\{h_{\U}(v):v\in\ell_\infty(T),\ |v|\leq b\}
\]
is lower semicontinuous. The same holds for $1-b$. Since the sum
of the two functions is constant, both are continuous.

If the measures in the following lemma were countably additive, one
could simply estimate the measure of $\bigcup_i E_i$ by the sum of
the measures of the $E_i$. For finitely additive measures we only
need to consider the indices preceding a prescribed integer, which
may depend on the point.

\begin{lemma}\label{lem:selection}
Let $\U\mapsto\sigma_{\U}$ be a bounded weak$^*$ continuous map from
$\Ns$ into the positive cone of $\ba(\Omega)$. Let
$p\colon\Omega\to\N\cup\{0\}$, $\eta>0$ and $E_i\subseteq\Omega$
satisfy $\sigma_{\U}(E_i)\leq\eta\,2^{-i}$ for every $i\in\N$
and $\U\in\Ns$. For every infinite set $M_0\subseteq\N$ there exists
an infinite $M\subseteq M_0$ such that, for all $\U\in M^*$,
\begin{equation}\label{eq:selection}
 \sigma_{\U}\bigl(\{\omega:p(\omega)\in M,\ 
      \omega\in E_i\text{ for some }i\in M,\ i<p(\omega)\}\bigr)
 \leq3\eta .
\end{equation}
\end{lemma}

\begin{proof}
For $B\subseteq\N$ put $g_B(\U)=\sigma_{\U}(p^{-1}(B))$ and let
\[
 b=\inf_{\substack{B\subseteq M_0\\B\ \text{infinite}}}
                    \sup_{\U\in B^*}g_B(\U).
\]
Choose an infinite $P\subseteq M_0$ with $\sup_{P^*}g_P<b+\eta$.
We claim that
\begin{equation}\label{eq:local}
       g_{P\setminus B}(\U)\leq\eta
          \qquad (B\subseteq P,\ \U\in B^*).
\end{equation}
Otherwise, by continuity, there would be an infinite $C\subseteq B$
with $g_{P\setminus B}>\eta$ on $C^*$. Since
$g_C+g_{P\setminus B}\leq g_P$, this would imply
$\sup_{C^*}g_C<b$.

Write $P$ as the disjoint union of infinite sets $P_k$, $k\geq1$,
and consider the set
\[
 F=\bigcup_{k=1}^\infty
      \Big(p^{-1}(P_k)\cap\bigcup_{i=1}^k E_i\Big).
\]
For each $k$ we have
$F\subseteq p^{-1}(P\setminus P_k)\cup\bigcup_{i=1}^k E_i$.
Hence, by \eqref{eq:local}, $\sigma_{\U}(F)\leq2\eta$ for
$\U\in P_k^*$. By continuity the same inequality holds on the
closure of $\bigcup_k P_k^*$. By compactness we can find a clopen
set $C^*$, with $C\subseteq P$, such that
\[
 \overline{\bigcup_k P_k^*}\ \subseteq C^*
       \subseteq \{\U\in P^*:\sigma_{\U}(F)<3\eta\}.
\]
In particular, $P_k\setminus C$ is finite for every $k$.

Put $n_0=0$. Having chosen $n_{j-1}$, take $k_j>n_{j-1}$ and
$n_j\in C\cap P_{k_j}$ with $n_j>n_{j-1}$. Set $M=\{n_j:j\geq1\}$.
If $p(\omega)=n_j$, every $i\in M$ with $i<p(\omega)$ satisfies
$i\leq k_j$. Thus the set in \eqref{eq:selection} is contained in $F$,
and the result follows from $M^*\subseteq C^*$.
\end{proof}

\section{The dual of the quotient}\label{sec:dual}

We first give a lemma which will allow us to choose the functions
used in the proof of Theorem~\ref{thm:dual}. All the measures in the
lemma are defined on the same set $\Gamma$.

\begin{lemma}\label{lem:functions}
Let $Y$ be a closed subspace of $\ell_\infty(\Gamma)$,
$(\mu_n)\subseteq B_{\ba(\Gamma)}$ and $(z_j)\subseteq B_Y$.
Suppose that $\mu_n|_Y\to0$ in the weak$^*$ topology of $Y^*$ and
that for some $a>0$,
\begin{equation}\label{eq:limits}
       \lim_j\mu_n(z_j)\geq4a\qquad(n\in\N).
\end{equation}
Let $\U\mapsto\rho_{\U}$ be a bounded weak$^*$ continuous family
of positive measures indexed by $\Ns$. Given $\alpha_i>0$, $i\in\N$,
there are $n_1<n_2<\cdots$ and $w_i\in 2B_Y$ such that, for
$M=\{n_i:i\in\N\}$,
\begin{equation}\label{eq:small}
 \begin{aligned}
 \mu_{n_i}(w_i)&>3a,\\
 |\mu_{n_j}|(|w_i|)&<\alpha_i &&(j>i),\\
 \rho_{\U}(|w_i|)&<\alpha_i &&(\U\in M^*).
 \end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:constant} we can find an infinite $P\subseteq\N$
such that $\U\mapsto\rho_{\U}(|v|)$ is constant on $P^*$ for
every $v$ in the rational linear span of the $z_j$. By a diagonal
argument we may further assume that $|\mu_n|(|v|)$ converges as
$n\to\infty$ in $P$ for each such $v$. Both assertions extend to the
real linear span by uniform boundedness. Fix $\U_0\in P^*$ and put
\[
  \rho=\rho_{\U_0},\qquad
  \nu=\wstar\text{-}\lim_{n\to\U_0}|\mu_n|,\qquad m=\rho+\nu .
\]

Consider the Hilbert space obtained from $\ell_\infty(\Gamma)$
with the seminorm $v\mapsto m(v^2)^{1/2}$ by factoring out the null
space and completing. The images of the $z_j$ form a bounded sequence.
Passing to a weakly convergent subsequence in this Hilbert space and
applying Mazur's lemma, we obtain successive convex blocks $b_j$ of
the original sequence whose images converge in norm. Hence
\[
 m(|b_j-b_k|)\leq m(\one)^{1/2}m((b_j-b_k)^2)^{1/2}
                        \longrightarrow0\qquad(j,k\to\infty).
\]
Clearly, \eqref{eq:limits} still holds for $(b_j)$.

Put $n_0=0$ and suppose that $n_l$ and $w_l$ have been chosen
for $l<i$, with $m(|w_l|)<\alpha_l/2$. Choose $j$ so large that
$m(|b_k-b_j|)<\alpha_i/2$ for all $k>j$. Since $b_j\in Y$ and
$\nu(|w_l|)<\alpha_l/2$ for $l<i$, we can take $n_i\in P$,
$n_i>n_{i-1}$, such that
\[
 |\mu_{n_i}(b_j)|<a/2,\qquad
 |\mu_{n_i}|(|w_l|)<\alpha_l\quad(l<i).
\]
Now choose $k>j$ with $\mu_{n_i}(b_k)>7a/2$ and set $w_i=b_k-b_j$.
Then $\mu_{n_i}(w_i)>3a$ and $m(|w_i|)<\alpha_i/2$.
Since $\rho_{\U}(|w_i|)=\rho(|w_i|)$ on $P^*$, this completes the
induction.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dual}]
After multiplying $D$ by a scalar we may assume that for some $H\geq1$,
\[
 H^{-1}\|x\|_1\leq\|Dx\|_1\leq\|x\|_1\qquad(x\in\ell_1(S)).
\]
Put $Y=\ker D^*$ and suppose that $Y$ fails the Grothendieck property.
Passing to a subsequence and changing signs if necessary, we may
choose a weak$^*$ null sequence $(\xi_n)$ in $B_{Y^*}$, an element
$\Psi\in B_{Y^{**}}$ and $a>0$ such that $\Psi(\xi_n)\geq4a$ for all $n$.
Extend $\xi_n$ to $\mu_n\in B_{\ba(\Gamma)}$ by the Hahn--Banach
theorem. By Goldstine's theorem, for each $j$ choose $z_j\in B_Y$
such that $|\mu_n(z_j)-\Psi(\xi_n)|<1/j$ for $n\leq j$.
Thus \eqref{eq:limits} holds.

For $\U\in\Ns$ put $\mu_{\U}=\wstar\text{-}\lim_{n\to\U}\mu_n$.
As $\mu_{\U}$ vanishes on $Y$, there is a unique $h_{\U}\in\ba(S)$
satisfying
\begin{equation}\label{eq:lift}
   \mu_{\U}(f)=h_{\U}(D^*f)\quad(f\in\ell_\infty(\Gamma)),\qquad
   \|h_{\U}\|\leq H.
\end{equation}
Indeed, for $b\in\ell_\infty(S)$ extend the functional $Dx\mapsto b(x)$
to $f\in\ell_\infty(\Gamma)$ with $\|f\|\leq H\|b\|$. Then $D^*f=b$
and the value $h_{\U}(b)=\mu_{\U}(f)$ is independent of the extension.
This also shows that $\U\mapsto h_{\U}$ is weak$^*$ continuous.
By the observation following Lemma~\ref{lem:constant}, we may pass to
a subsequence so that $\U\mapsto|h_{\U}|$ is weak$^*$ continuous.

Our aim is to find $f\in\ell_\infty(\Gamma)$ for which the left-hand
side of \eqref{eq:lift} is large and the right-hand side is small.
To estimate $D^*f$ we will compare the values of $f$ at two coordinates
of $De_s$ at a time. For $s\in S$ put
\[
 d_s=De_s,\qquad \lambda_s(y)=\frac{|d_s(y)|}{\|d_s\|_1}
                            \quad(y\in\Gamma).
\]
Each $\lambda_s$ is a countably supported probability measure on
$\Gamma$. Write $\lambda_s^2=\lambda_s\otimes\lambda_s$ and
$\Omega=S\times\Gamma\times\Gamma$. For $b\in\ell_\infty(\Omega)$ put
\begin{equation}\label{eq:sigma}
 \sigma_{\U}(b)=|h_{\U}|\Big(s\mapsto
     \sum_{y,z\in\Gamma}\lambda_s(y)\lambda_s(z)b(s,y,z)\Big).
\end{equation}
This defines a weak$^*$ continuous family of positive measures on
$\Omega$ of norm at most $H$. The two marginals on $\Gamma$ coincide.
We denote their common value by $\rho_{\U}$. Thus
\[
 \rho_{\U}(v)=|h_{\U}|\Big(s\mapsto
            \sum_{y\in\Gamma}\lambda_s(y)v(y)\Big)
                 \qquad(v\in\ell_\infty(\Gamma)).
\]

Choose $\delta,\tau>0$, an integer $R\geq2$ and $\eta>0$ such that
\begin{equation}\label{eq:parameters}
 \delta+8\eta<a,\qquad
 H(\delta+8\tau+2/R)+6R\eta/\tau^2<a.
\end{equation}
We first choose $\delta$ and $\tau$ sufficiently small, then $R$
sufficiently large and finally $\eta$ sufficiently small. Apply
Lemma~\ref{lem:functions} with $\alpha_i=\eta\delta\,2^{-i}$.
After relabelling the subsequence and restricting the families of
measures accordingly, \eqref{eq:small} gives $w_i\in2B_Y$ with
\begin{equation}\label{eq:tests}
 \mu_i(w_i)>3a,\quad
 |\mu_n|(|w_i|)<\eta\delta\,2^{-i}\quad(n>i),\quad
 \rho_{\U}(|w_i|)<\eta\delta\,2^{-i}\quad(\U\in\Ns).
\end{equation}

The estimates for the $w_i$ will be used in two different ways.
The bounds on the $\rho_{\U}(|w_i|)$ will allow us to compare the
indices chosen at two coordinates of $d_s$. The bounds on the
$|\mu_n|(|w_i|)$ will ensure that the resulting function still has
a large integral against $\mu_n$ for infinitely many $n$.

We now choose infinite sets
$\N=M_0\supseteq M_1\supseteq\cdots\supseteq M_R$.
Having chosen $M_l$, put
\[
 p_l(y)=\min\{i\in M_l:|w_i(y)|>\delta\}\qquad(y\in\Gamma),
\]
where the minimum of the empty set is taken to be zero. Apply
Lemma~\ref{lem:selection} to $p(s,y,z)=p_l(y)$ and
$E_i=\{(s,y,z):|w_i(z)|>\delta\}$. By \eqref{eq:tests},
$\sigma_{\U}(E_i)\leq\delta^{-1}\rho_{\U}(|w_i|)\leq\eta\,2^{-i}$.
We obtain an infinite set $M_{l+1}\subseteq M_l$ such that, writing
\begin{equation}\label{eq:pairs}
 B_l=\{(s,y,z):p_l(y)\in M_{l+1},\
 |w_i(z)|>\delta\text{ for some }i\in M_{l+1},\ i<p_l(y)\},
\end{equation}
we have $\sigma_{\U}(B_l)\leq3\eta$ for all $\U\in M_{l+1}^*$.
This completes the construction for $0\leq l<R$.

Keeping the functions $p_l$ fixed, choose an infinite $M\subseteq M_R$
such that
\begin{equation}\label{eq:later}
 |\mu_n|\bigl(\{y:p_l(y)\in M,\ p_l(y)>n\}\bigr)<\eta
                   \qquad(n\in M,\ 0\leq l<R).
\end{equation}
Indeed, take the least element $n$ of $M_R$ and partition the
remaining set into $K>R/\eta$ infinite sets. For at least one of
these sets $P$ we have
$\sum_{l=0}^{R-1}|\mu_n|(p_l^{-1}(P))<\eta$. Proceed in the same way
with $P$ in place of $M_R$. The set of the successive least elements
satisfies \eqref{eq:later}.

For $0\leq l<R$ put
\begin{equation}\label{eq:average}
 A_l=p_l^{-1}(M),\qquad
 f_l(y)=
 \begin{cases}
  w_{p_l(y)}(y),&y\in A_l,\\
  0,&y\notin A_l,
 \end{cases}
 \qquad f=\frac1R\sum_{l=0}^{R-1} f_l .
\end{equation}
Observe that $\|f_l\|_\infty\leq2$ and
$A_0\subseteq A_1\subseteq\cdots\subseteq A_{R-1}$.
In fact, if $p_l(y)\in M$, then $p_l(y)$ belongs to all the
subsequent sets $M_j$, and hence $p_j(y)=p_l(y)$ for $l<j<R$.

Fix $\U\in M^*$. We first estimate $\mu_{\U}(f)$.
For $n\in M$ it follows from \eqref{eq:tests} that
\[
 |\mu_n|\Big(\bigcup_{i<n}\{y:|w_i(y)|>\delta\}\Big)
 \leq\delta^{-1}\sum_{i<n}|\mu_n|(|w_i|)\leq\eta.
\]
Outside this set and the one in \eqref{eq:later} we have
$|f_l(y)-w_n(y)|\leq\delta$. Indeed, if $|w_n(y)|>\delta$, then
$p_l(y)=n$, and otherwise $f_l(y)=0$. On the union of the two sets
the difference is bounded by four. Thus
\[
 |\mu_n(f_l)-\mu_n(w_n)|\leq\delta+8\eta<a .
\]
By \eqref{eq:tests} we have $\mu_n(f)>2a$ for all $n\in M$, whence
\begin{equation}\label{eq:lower}
                         \mu_{\U}(f)\geq2a .
\end{equation}

It remains to estimate $h_{\U}(D^*f)$. For $s\in S$ set
$B_l(s)=\{(y,z):(s,y,z)\in B_l\}$ and put
\[
 N=\{s\in S:\lambda_s^2(B_l(s))>\tau^2
                         \text{ for some }0\leq l<R\}.
\]
Since $\U\in M_{l+1}^*$ for every $l<R$, by \eqref{eq:sigma} we obtain
\begin{equation}\label{eq:exceptions}
 |h_{\U}|(N)\leq \frac1{\tau^2}\sum_{l=0}^{R-1}\sigma_{\U}(B_l)
                     \leq\frac{3R\eta}{\tau^2}.
\end{equation}

Fix $s\notin N$ and write $\lambda=\lambda_s$. We claim that for
$1\leq l<R$,
\begin{equation}\label{eq:column}
 \lambda(A_{l-1})>\tau\quad\Longrightarrow\quad
                    |(D^*f_l)(s)|\leq\delta+8\tau .
\end{equation}
Suppose that $\lambda(A_{l-1})>\tau$. For $y\in\Gamma$ let
\[
 C_y=\{z:(y,z)\in B_{l-1}(s)\text{ or }(z,y)\in B_l(s)\}.
\]
As $\sum_y\lambda(y)\lambda(C_y)\leq2\tau^2$, we can choose
$y\in A_{l-1}$ with $\lambda(C_y)\leq2\tau$. Put $q=p_{l-1}(y)$.
Then $q\in M$ and $|w_q(y)|>\delta$. We show that
\begin{equation}\label{eq:comparison}
            |f_l(z)-w_q(z)|\leq\delta\qquad(z\notin C_y).
\end{equation}

Let $z\notin C_y$. As $(y,z)\notin B_{l-1}(s)$, no $i\in M_l$
with $i<q$ satisfies $|w_i(z)|>\delta$. If $|w_q(z)|>\delta$, we
therefore have $p_l(z)=q$ and $f_l(z)=w_q(z)$. Suppose now that
$|w_q(z)|\leq\delta$. If $p_l(z)\in M$, then $p_l(z)>q$.
But $q,p_l(z)\in M_{l+1}$ and $|w_q(y)|>\delta$, so that
$(z,y)\in B_l(s)$ by \eqref{eq:pairs}, a contradiction. Hence
$f_l(z)=0$, which proves \eqref{eq:comparison}.

Since $w_q\in\ker D^*$, we have
\[
 |(D^*f_l)(s)|
 \leq\|d_s\|_1\sum_z\lambda(z)|f_l(z)-w_q(z)|
 \leq\delta+4\lambda(C_y)\leq\delta+8\tau.
\]
This proves \eqref{eq:column}. On the other hand, if
$\lambda(A_l)\leq\tau$, then $|(D^*f_l)(s)|\leq2\tau$ by
\eqref{eq:average}. Since the sets $A_l$ are increasing, the only
index for which neither estimate applies is the first $l$, if any,
with $\lambda(A_l)>\tau$. For this index we use the bound two.
Averaging we get
\[
                |(D^*f)(s)|\leq\delta+8\tau+2/R\qquad(s\notin N).
\]
Finally, by \eqref{eq:exceptions} and \eqref{eq:parameters},
\[
 |h_{\U}(D^*f)|\leq H(\delta+8\tau+2/R)+2|h_{\U}|(N)
            \leq H(\delta+8\tau+2/R)+6R\eta/\tau^2<a .
\]
This contradicts \eqref{eq:lift} and \eqref{eq:lower}.
\end{proof}

\section{Proof of Theorem~\ref{thm:main}}\label{sec:conclusion}

Let $L$, $D_0$ and $X$ be as in Section~\ref{sec:construction}.
By \eqref{eq:F} the coordinate map $T\colon L\to\ell_1(\Gamma)$,
where $\Gamma$ is the disjoint union of the index sets of all the
summands, is an isomorphism. Hence $TD_0$ is an isomorphic embedding
and
\[
 X^*\simeq\big(\ell_1(\Gamma)/TD_0\ell_1(I\times\N)\big)^*
        \simeq\ker (TD_0)^* .
\]
By Theorem~\ref{thm:dual}, $X^*$ is Grothendieck.
Proposition~\ref{prop:quotient} shows that $X$ is Grothendieck and
contains $\ell_1(I)$ isometrically. Since $|I|=|\Gamma|=\cfr$, the
density of $X$ is $\cfr$.

For the complex case equip the complexification of $X$ with the norm
\[
       \|x+iy\|=\frac14\int_0^{2\pi}\|x\cos t-y\sin t\|\,dt.
\]
On the complexification of the copy of $\ell_1(I)$ this is precisely
the complex $\ell_1$-norm, since
$\int_0^{2\pi}|a\cos t-b\sin t|\,dt=4|a+ib|$ for $a,b\in\R$.
As a real space the complexification is isomorphic to $X\oplus X$.
For any complex Banach space $E$, the map $x^*\mapsto\Re x^*$ is a
real linear isometry from $E^*$ onto the dual of the underlying real
space and preserves both weak and weak$^*$ convergence in either
direction. Since finite sums of Grothendieck spaces are Grothendieck,
the assertion follows for the complexification and its dual.

Theorem~\ref{thm:dual} also holds over $\C$. Indeed, the underlying
real space of $\ell_1(S,\C)$ is isomorphic to
$\ell_1(S\times\{1,2\},\R)$ by taking real and imaginary parts,
and similarly for $\Gamma$. Apply the real result to the underlying
real embedding. The real-part map identifies the kernel of the complex
adjoint with that of the real adjoint.\qed

\section*{Acknowledgments}

The original draft was generated exclusively by GPT-Astra 6.3
in response to a request to solve Problem~6 of \cite{diestel}.
The manuscript has so far undergone almost no human revision, and
the arguments have not been subjected to systematic independent
verification.


\begin{thebibliography}{99}

\bibitem{bendova}
H. Bendov\'a, \emph{Quantitative Grothendieck property},
J. Math. Anal. Appl. \textbf{412} (2014), no.~2, 1097--1104.
\href{https://doi.org/10.1016/j.jmaa.2013.11.033}{doi:10.1016/j.jmaa.2013.11.033}.

\bibitem{diestel}
J. Diestel, \emph{Grothendieck spaces and vector measures},
in \emph{Vector and Operator Valued Measures and Applications}
(Proc. Sympos., Alta, Utah, 1972), D.~H. Tucker and H.~B. Maynard
(eds.), Academic Press, New York, 1973, 97--108.
\href{https://doi.org/10.1016/B978-0-12-702450-9.50015-4}{doi:10.1016/B978-0-12-702450-9.50015-4}.

\bibitem{gk}
M. Gonz\'alez and T. Kania,
\emph{Grothendieck spaces: the landscape and perspectives},
Japan. J. Math. \textbf{16} (2021), no.~2, 247--313.
\href{https://doi.org/10.1007/s11537-021-2116-3}{doi:10.1007/s11537-021-2116-3}.
\href{https://arxiv.org/abs/2102.03838}{arXiv:2102.03838}.

\end{thebibliography}
\end{document}